\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A cubic and a smooth affine quartic in a cyclotomic tower},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries A cubic and a smooth affine quartic in a cyclotomic tower}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct two equations over subrings of the real cyclotomic \(\Z_3\)-extension.
One plane cubic counts the distinct outputs of a program after an exponential substitution.
A smooth affine quartic in four unknowns represents all computably enumerable sets with polynomial dependence on the input, although each member has dense rational points and points over every \(\Z_p\).
A two-descent keeps the elliptic points rational throughout the tower.
We select prime multiples by real and \(3\)-adic conditions, control their denominators and use the tangent at a rational point to obtain a sum of three squares.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The theorem of Davis, Putnam, Robinson and Matiyasevich
\cite{DPR,Mat} represents computably enumerable sets by
Diophantine equations. The number of witnesses and the choice
of their ring lead to distinct questions. Sun and Xie~\cite{SX}
give bounds of four nonnegative or five unrestricted integers.
Here the variables range over rings in which we choose
infinitely many rational primes to invert.

Poonen~\cite{Poonen03} used the denominators of prime
multiples of a point on a rank-one elliptic curve to construct
large subrings of \(\Q\) with undecidable Hilbert's tenth
problem. Poonen and Shlapentokh~\cite{PS35} extended
elliptic methods to number fields. Eisentr\"ager, Everest
and Shlapentokh~\cite{EES} treated partitions of primes with
prescribed densities. Shlapentokh~\cite{Shlap70} studied the
use of stable ranks over algebraic extensions, and
Ray~\cite{Ray70} examined rank constancy in cyclotomic towers.

Our aim is to retain both a count and a uniform representation
as the ambient ring grows. The rank calculation will give
equality of the point groups. This lets us work with rational
coordinates on the elliptic curve even when a solution of
the quartic has irrational entries. We first construct an
intermediate quintic, where the square-root variable is
absorbed by a translation. The tangent construction then
gives the lower degree without changing the rings.

Let \(W_i\) be an effective enumeration of the computably
enumerable subsets of \(\mathbb N\). Write
\(\nu=\langle i,e\rangle=(i+e)(i+e+1)/2+e\) and let
\(D_{i,e}\) be the set of distinct outputs of program \(i\)
on input \(e\), in a separate universal enumeration.
Use \(L_\infty=\bigcup_{j\ge0}\Q(\zeta_{3^{j+1}}+
\zeta_{3^{j+1}}^{-1})\) and \(R_S=\Z[1/p:p\in S]\).
Set
\[
 z=39X,\qquad g(z)=(z-4)^3-25(z-4)=36+23z-12z^2+z^3 .
\]
Our two polynomials are
\begin{align}
 F(b,X,Y)&=(6+13b(1+3Y))^2-g(z),\label{eq:cubic70}\\
 C_m(z)&=36+23z-13z^2+11(mz-1)^2,\notag\\
 G(m,X,U,V,W)&=(W^2+C_m(z)+U^2+V^2)^2-4W^2g(z).
 \label{eq:oval70}
\end{align}

\begin{theorem}\label{th:orbit70}
There exist disjoint recursive sets \(T^+,T^-\) of primes,
both of natural density zero among the primes, with
\(\sum_{p\in T^+}p^{-2/3}<\infty\).
For every unital subring \(R\subseteq L_\infty\) such that
\(R\cap\Q=R_S,\ T^+\subseteq S,\ S\cap T^-=\varnothing\),
the following hold simultaneously for all \(i,e\).
\begin{enumerate}
\item The smooth plane cubic \(F(3^{\nu+3},X,Y)=0\)
has exactly \(\#D_{i,e}\) solutions in \(R^2\), all rational.
\item With \(m=16+4\nu\) we have
\[
 e\in W_i\quad\Longleftrightarrow\quad
 \exists X,U,V,W\in R\qquad G(m,X,U,V,W)=0.
\]
The quintic is geometrically integral. At every affirmative
input even its \(R_S\)-points are Zariski dense.
\end{enumerate}
For every computable \(\delta\in[0,1]\) we can take \(S\)
recursive with relative density \(\delta\) in every reduced
arithmetic progression.
\end{theorem}
Here is the main representation. In the same rings put
\[
 Q_m=\big(U^2+V^2+W^2+72+23z-26z^2+99(mz-1)^2\big)^2-144g(z).
\]

\begin{restated}{th:quart70}
For every integer \(m\ge16\) the affine hypersurface \(Q_m=0\)
is smooth and geometrically integral of degree four. It has
Zariski dense rational points and a point over every
\(\Z_p\), which at each \(p\) can be chosen independently
of \(m\). With \(m=16+4\langle i,e\rangle\), for every
ring \(R\) in Theorem~\ref{th:orbit70},
\[
             e\in W_i
      \quad\Longleftrightarrow\quad Q_m(R)\ne\varnothing .
\]
Here \(Q_m(R)\) denotes the zero set in \(R^4\).
In the affirmative case even \(Q_m(R_{T^+})\) is
Zariski dense.
\end{restated}

The two statements use the same choices of inverted primes.
For \(R=\Z\) every one of these quartics has empty zero set.
Their degree counts only \(X,U,V,W\). The substitutions for
the program index and its input have integer coefficients.
The proof of Theorem~\ref{th:quart70} is in
Section~\ref{sec:quart70}.

For example, with \(\nu=0\) the cubic parameter is \(27\).
Its selected points have
\((\ell-1)/2\equiv9\bmod27\) and real centre \(18\).
The second equation uses centre \(16\) at the same input.
The separation permits unrelated enumerations in the two parts.
The proof follows these two maps.
\[
\begin{tikzcd}[column sep=large,row sep=large]
  F=0 \arrow[r, "{(X,Y)\mapsto(z-4,6+13b(1+3Y))}"]&
 E_5 \\
 G=0 \arrow[r, "{W\ne0}"'] &
 \{y^2=g(z),\ U^2+V^2+w^2=g(z)-C_m(z)\}
 \arrow[u, "{(z,y)\mapsto(z-4,y)}"']
\end{tikzcd}
\]

\section{A fixed group of elliptic points}
Put \(u_j=\zeta_{3^{j+1}}+\zeta_{3^{j+1}}^{-1}\)
for compatible primitive roots, \(L_j=\Q(u_j)\),
\(L_\infty=\bigcup_{j\ge0}L_j\). We have \(u_0=-1\).
We will use the curve \(E_5:y^2=x^3-25x\).
\subsection{Signs of units}

Write \(N:=3^j\). The group \(\operatorname{Gal}(L_j/\Q)\)
is cyclic of order \(N\), generated by the action of two on
roots of unity. Indeed two is primitive modulo nine, and the
order lifts at every subsequent step by
\(v_3(4^{3^a}-1)=a+1\). Thus two is inert in \(L_j\).
For \(j>0\) the three conjugates over the preceding
layer are the roots of
\[
                         T^3-3T-u_{j-1}.
\]
In particular each \(u_j\) is a unit.

Let \(g\) generate the Galois group. The conjugates of \(u_j\)
have independent sign vectors over \(\F_2\), recording negative
signs by ones. This holds at \(j=0\) since \(u_0=-1\).
For the induction put \(h=g^{N/3}\). The image of \(1+h+h^2\)
is the invariant subspace for \(h\), of dimension \(N/3\).
On the sign vector of \(u_j\) the projection is the sign of
the relative norm \(u_{j-1}\). Thus its orbit spans that image.
The kernel is irreducible as a module for \(g\), being killed
by \(1+T^{N/3}+T^{2N/3}\), irreducible of degree \(2N/3\)
over \(\F_2\) by the order of two modulo \(N\).
The vector has nonzero component there since the three real
roots over any preceding embedding sum to zero and cannot all
have the same sign. This proves the induction.

The conjugates of \(u_j\) are circular units since
\(\zeta+\zeta^{-1}=\zeta^{-1}(1-\zeta^4)/(1-\zeta^2)\).
By the sign calculation and the unit theorem they
generate the unit group modulo squares. Thus the circular
unit index is odd, and this index is the ordinary class
number of \(L_j\) by the prime-power conductor formula
\cite[Theorem~8.2]{Wash36}. Full signatures identify the
ordinary and narrow class groups.

Finally, if a unit \(a\) satisfies \(a\equiv b^2\bmod4\),
the element \((b+\sqrt a)/2\) satisfies an integral monic
quadratic of discriminant \(a\). A nonsquare \(a\) would
give an extension unramified at all finite places, excluded
by the narrow class number. The same argument applies to
a square congruence in the dyadic completion since there
is just one place over two and \(b\) can be lifted modulo
four.

\subsection{Two-descent}
Use full two-descent, with coordinates \(x,x-5\)
in \(L_j^\times/L_j^{\times2}\), and \(x+5\) their product.
For clarity the map on \(E_5(L_j)/2E_5(L_j)\) is injective.
For a root \(e\) the coordinate \(x-e\) has value one
at infinity and at \((e,0)\) has value
\(\prod_{e'\ne e}(e-e')\). The chord rule gives the
homomorphisms by evaluating the intersection polynomial
at \(e\), removing a factor \(X-e\) when necessary.
For the kernel, if \(s_i^2=x-e_i\) choose signs with
\(\prod s_i=-y\). A half has coordinates
\(x+\sum_{i<j}s_i s_j\) and
\(-y-(\sum_i s_i)\sum_{i<j}s_i s_j\), as follows by
substitution in the tangent rule. The formula includes
the case of one vanishing \(s_i\).

\begin{lemma}\label{lem:fivecurve70}
For \(E_5:y^2=x^3-25x\) one has
\(E_5(L_\infty)=E_5(\Q)\), and this group has rank one.
\end{lemma}
\begin{proof}
The prime five is inert in each \(L_j\), since
\(v_3(5^{2\cdot3^b}-1)=b+1\) by cubing.
Two is inert as well. The preceding calculation
gives odd narrow class number for \(L_j\), all unit signatures,
and the following two consequences. A totally positive unit is
a square, and any global unit that is a square modulo four at
the dyadic place is a square. For the latter assertion use the
same quadratic discriminant argument there, now over \(L_j\).

Use the two-descent above with roots
\(0,5,-5\). Translating by two-torsion makes the orders of
\(x,x-5\) at five both even, since the two order-parity
vectors of \((0,0),(5,0)\) are \((0,1),(1,0)\).
Apart from the identity the three factors are then nonzero.
Away from two and five they have even orders, by their
differences and the square product. At two the order of \(x\)
is even by the curve equation. Thus \(x\) has a global unit
class. Since \(x+5>0\) in every real embedding,
\((x-5)/x\) is totally positive. Up to squares it is
therefore \(1\) or \(2\), by odd class number and the unit
signatures. Its reduction at five is one, since the two even
orders force \(v_5(x)\le0\). Two stays nonsquare in the
odd degree residue extension. Hence the classes of \(x,x-5\)
agree and \(x+5=w^2\).

If \(v_2(x)<0\), removing the even power of two from \(x\)
gives a local unit square modulo four by \(x=w^2-5\).
The global unit class is trivial. If \(v_2(x)>0\), use
\(-(x-5)\equiv1\bmod4\) to get the class of \(-1\).
In applying the unit criterion, passing to a global unit
representative only changes the local unit by a square unit.

Suppose \(v_2(x)=0\). Both \(x+5,x-5\) have even order,
and they differ by ten, so both are units. Write \(x=t^2(x-5)\).
Then \(t,w\) are units with
\[
 w^2-5=t^2(w^2-10),\qquad tw\equiv w+1\pmod2 .
\]
Squaring the congruence gives \((tw)^2\equiv(w+1)^2\bmod4\).
Substitution shows \(t^2\equiv w+1\bmod2\).
Consequently \(\bar w^2=\bar w+1\), since
\(\bar w+1=\overline{tw}\ne0\). This is impossible in the
residue field of odd degree over \(\mathbb F_2\).

There are at most two normalised pairs, hence at most
eight classes before translation, giving rank at most one.
The point \((25/4,75/8)\) has infinite order by the
Nagell--Lutz theorem~\cite{AEC}. A point of order three would have
\(3x^4-150x^2-625=0\) by duplication, hence
\(x^2=25\pm50\sqrt3/3\), impossible in odd degree.
At three the curve has good reduction and the extension
is totally ramified. Every difference between a prime-to-three
torsion point and its conjugate therefore reduces to the
identity. Reduction is injective on this torsion, so each
such point is rational. The rank over \(\Q\) equals the rank over \(L_j\), so the differences of conjugates
of a point with that point are rational torsion and give a
homomorphism from a three-group. It vanishes.
\end{proof}

\section{Selecting the allowed denominators}

In particular both conclusions hold at once over all layers
of the localised tower, their union and every intermediate
ring containing \(R_S\). In (i) the input substitution is
exponential. In (ii) even the substitution has integer
polynomial coefficients. We use the denominator method of
Poonen~\cite{Poonen03}, with the real and local conditions
imposed together. The sphere in (ii) adapts the construction
of Section~182 of~\cite{Full56}. We give the details for this
curve, which has full rational two-torsion and complex
multiplication.

\subsection{Odd orders on the curve with roots \(0,5,-5\)}
\label{sec:orders70}

\begin{lemma}\label{lem:orders70}
On \(E_5:y^2=x^3-25x\) put \(P=(-4,6)\). Then
\[
     E_5(L_\infty)=E_5(\Q)=\Z P\oplus E_5[2].
\]
For each odd \(n\ge3\) a good prime \(p\) exists at which
the reduction of \(P\) has order exactly \(n\). Such a prime
can be found effectively. The orders at \(3,7,13,37\) are
\(2,4,5,3\), respectively. In particular if \(Q=[n]P+T\)
with \(T\in E_5[2]\) reduces to \(P\) at both \(13\) and
\(3\), then \(T=O\) and \(n\) is odd.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:fivecurve70} gives the first equality and
rank one. The group sizes at three and seven are four
and eight. This follows at three by evaluating the cubic,
and at seven by pairing \(x\) with \(-x\), since \(-1\)
is nonsquare. Reduction injects torsion of order prime
to the residue characteristic~\cite[Chapter~VII]{AEC}.
The two sizes therefore leave exactly the four visible
points of order dividing two.

For a nontorsion rational point \(R\) write
\(x(R)=u/v\) in lowest terms with \(v>0\), and put
\(h(R)=\log\max(|u|,v)\). Duplication gives the pair
\[
                (u^2+25v^2)^2,\qquad 4uv(u^2-25v^2).
\]
Before cancellation its maximum absolute entry lies between
\(\exp(4h(R))\) and \(676\exp(4h(R))\). The common divisor
divides \(2500=4\cdot5^4\). Indeed no other prime than
two and five can divide both entries. At two the numerator
is odd or has order two. At five only \(5\mid u\) needs
attention. The numerator has order at most four unless
\(v_5(u)=1\) and \(25^{-1}u^2+v^2\equiv0\bmod5\).
In that case the denominator has order three.

Put
\(\mathcal H(R)=\lim_{a\to\infty}4^{-a}h([2^a]R)\).
This is the quadratic canonical height with full \(x\)-height
normalisation~\cite[Chapter~VIII]{AEC}. Telescoping gives
\[
 |\mathcal H(R)-h(R)|\le c:=\tfrac13\log2500<3.
\]
The point \(P\) is nontorsion by the torsion calculation.
Since \(x([2]P)=1681/144\), we obtain
\[
       1<\frac{\log1681-c}{4}\le\eta:=\mathcal H(P)
                        \le\frac{\log1681+c}{4}.
\]
If the image of \(P\) in the free quotient had index at
least two, a lift \(R\) of a generator would satisfy
\[
  h(R)\le\eta/4+c\le(\log1681+17c)/16<\log26,
\]
where the last inequality is \(1681^3\cdot2500^{17}<26^{48}\).
The denominator of \(x(R)\) is a square, by orders in the
curve equation at a pole. For \(1\le b\le5\),
\(-25\le u\le25\) and \(\gcd(u,b)=1\), the test that
\(u^3-25ub^4\) be a nonnegative square gives exactly
\[
\begin{array}{c|l}
 b&u\\ \hline
 1& -5,-4,0,5\\
 2&25\\
 3&-5\\
 4,5&\text{none}
\end{array}
\]
These are the abscissas \(u/b^2\) of torsion points or
of \(\pm P\) translated by two-torsion. In fact adding
\((0,0)\) and \((5,0)\) to \(P\) gives abscissas
\(25/4\) and \(-5/9\). This contradicts the supposed index.

Let \(d_n\) be the full positive denominator of \(x([n]P)\).
The compact oval has \(-5\le x\le0\) and contains \(P\).
Every odd multiple stays on it, so for odd \(n>0\)
\[
       \eta n^2-c-\log5\le\log d_n\le\eta n^2+c .
\]
The model is minimal since its discriminant is \(64\cdot25^3\),
of order less than twelve at both bad primes. The reduction
of \(P\) is smooth at two and five. At two it is a nonidentity
point equal to its inverse, and at five the smooth group of
the cuspidal cubic has order five. Thus the respective orders
are two and five. Use the smooth reduction group at these
two primes as in~\cite[Chapter~VII]{AEC}. At every prime \(p\),
writing \(t_p\) for this order of \(P\), one has
\(p\mid d_n\) exactly when \(t_p\mid n\).

If \(n\ge7\) is odd and no good prime has order \(n\),
each \(p\mid d_n\) admits a prime \(\ell\mid n/t_p\).
Then both \([n/\ell]P\) and \([n]P\) reduce to \(O\).
The formal parameter \(-x/y\) has order half the
denominator exponent. Formal multiplication by \(\ell\)
raises its order by \(v_p(\ell)\), since it has linear
coefficient \(\ell\) and no quadratic term in this odd
parameter. Consequently
\[
             d_n\mid n^2\prod_{\ell\mid n,\ \ell\ {\rm prime}} d_{n/\ell}.
\]
As \(\sum_{i\ge3}i^{-2}<1/2\), logarithms would give
\[
       n^2/2<\eta n^2/2
          \le c+\log5+(2+c/\log3)\log n <5+5\log n .
\]
This fails at seven and the difference increases thereafter.

Direct reduction of \([2]P=(1681/144,-62279/1728)\)
gives order four for \(P\) at seven, order three at
thirty-seven and order two at three. At thirteen, doubling
again gives \([4]P=-P\), so the order is five. These
computations supply the two small odd orders. Searching
the good primes and testing the finite group orders now
terminates for every indicated \(n\).
At thirteen the equality \([1-n]P=T\) on reduction puts
the reduced \(T\) in a group of odd order. Thus \(T=O\)
by injectivity on two-torsion. Reduction at three gives
\(2\mid n-1\).
\end{proof}

The exact enumeration and reductions are reproduced in
\path{checks/check_orders70.py}.

\subsection{Primes reserved for excluding unwanted indices}
\begin{lemma}\label{lem:cm70}
Let \(E_5:y^2=x^3-25x\), let \(N_p=\#E_5(\mathbb F_p)\)
at primes of good reduction, and let \(\omega(n)\) count
distinct prime divisors. For each fixed integer \(t\ge1\),
\[
       \#\{p\le X:p\nmid 10,\ \omega(N_p)<t\}=o(\pi(X)).
\]
For each sufficiently large odd prime \(\ell\) one can choose
a distinct good prime \(p_\ell\) with \(\ell\mid N_{p_\ell}\).
For every such choice the set of chosen primes has natural
density zero among the rational primes.
\end{lemma}
\begin{proof}
We adapt the argument of
\cite[Lemma~9.3 and Proposition~9.4]{Poonen03}.
The elliptic curve used there has no complex multiplication.
For \(E_5\) we obtain the independent divisibility tests directly.

Use finite lists of primes \(\ell\equiv1\bmod4\).
For independent events of probabilities \(1/(\ell-1)\),
the number of successes has mean \(\mu=\sum_\ell 1/(\ell-1)\)
and variance at most \(\mu\). The mean tends to infinity
by the prime number theorem in progressions. For \(\mu>t\)
the probability of fewer than \(t\) successes is at most
\(\mu/(\mu-t)^2\). In each application below we take the
prime counting limit first, with the list fixed.

For \(p\equiv3\bmod4\), pairing \(x\) and \(-x\) in the
quadratic character sum gives \(N_p=p+1\). Within this
progression the events \(p\equiv-1\bmod\ell\) have the stated
independent probabilities by the Chinese remainder theorem and
the prime number theorem in progressions. This also gives
infinitely many choices of \(p_\ell\) for each odd \(\ell\),
by taking \(p\equiv-1\bmod 4\ell\).

For \(p\equiv1\bmod4\), \(p\ne5\), we show that
\(N_p=\mathrm N(1-\alpha)\) for a Gaussian integer
\(\alpha\) of norm \(p\). Let \(\chi\) be a quartic character
on \(\mathbb F_p^\times\), put \(\phi=\chi^2\), and extend
both by zero. Put \(J=\sum_z\chi(z)\phi(1-z)\).
Substitution of \(z=x^2/25\), with \(1+\phi(z)\) preimages,
gives
\[
       N_p-p-1=\sum_x\phi(x^3-25x)=\chi(25)(J+\bar J).
\]
Indeed \(\phi(x)=\chi(25z)\) and \(\phi(-1)=1\).
In \(|J|^2\) set \(z=vw\) for the two summation variables
\(z,w\), omitting \(w=0\). The coefficient of \(\chi(v)\) is
\[
 \sum_{w\ne0}\phi(1-vw)\phi(1-w)
 =\begin{cases}
     p-2 & (v=1),\\
     -1-\phi(v)&(v\ne1).
   \end{cases}
\]
For the second line the substitution \((1-vw)/(1-w)\)
omits exactly \(1,v\) as \(w\) ranges outside \(0,1\).
Summing and using the nontriviality of \(\chi,\chi\phi\)
gives \(|J|^2=p\). Thus \(\alpha=-\chi(25)J\) works,
since \(\chi(25)=\pm1\).

For each \(\ell\) on the list fix one degree-one prime
\(\mathfrak l_\ell\) of \(\Z[i]\) above it.
Every odd prime ideal \(\mathfrak p\) has a unique generator
\(\eta\equiv1\bmod(1+i)^3\), since the four units represent
all four invertible residues there. As \(\mathfrak p\) ranges
over prime ideals ordered by norm, the residues of \(\eta\)
at the \(\mathfrak l_\ell\) are independent and uniform on
\(\prod_\ell\mathbb F_\ell^\times\) in the limit.
Indeed the ray class group modulo
\((1+i)^3\prod_\ell\mathfrak l_\ell\) is this product.
The ordinary class group is trivial, and the normalisation
at two removes precisely the diagonal action of the units.
Apply ray class reciprocity and the Chebotarev density
theorem~\cite{MilneCFT,TZ}.

For any fixed Gaussian unit \(\epsilon\) the events
\(\epsilon\eta\equiv1\bmod\mathfrak l_\ell\) therefore have
the desired probabilities, and each forces
\(\ell\mid\mathrm N(1-\epsilon\eta)\).
For a split rational prime \(p\) take
\(\mathfrak p=(\alpha)\). One of the four units gives
\(\epsilon\eta=\alpha\). Hence a prime with
\(\omega(N_p)<t\) contributes an ideal with fewer than \(t\)
successes for at least one of the four choices. The union bound
and the prime ideal theorem give an upper density among
rational primes at most \(4\mu/(\mu-t)^2\) for these split
exceptions, since the number of prime ideals of norm at most
\(X\) is asymptotic to \(\pi(X)\). Letting the list grow
proves the first assertion.

Finally, if \(p_\ell\le X\) and \(\omega(N_{p_\ell})\ge t\),
then \(2^{t-1}\ell\le N_{p_\ell}\le 2p_\ell+1\le3X\).
The number of such choices is at most \(\pi(3\cdot2^{1-t}X)\).
For fixed \(t\) the other choices contribute \(o(\pi(X))\).
Taking the upper density and then letting \(t\) grow proves
the last assertion.
\end{proof}

\subsection{Selecting primes with a real condition and a local condition}

Write \(x_n,y_n\) for the coordinates of \([n]P\) and
\(z_n=x_n+4\). For odd \(n\) let \(k=(n-1)/2\). At three
we have, for \(k\ne0\),
\begin{equation}\label{eq:localorbit70}
 v_3(y_n-6)=1+v_3(k),\qquad
 \frac{y_n-6}{3^{1+v_3(k)}}\equiv
                 \frac{k}{3^{v_3(k)}}\pmod3 .
\end{equation}
Indeed \([2]P\) has formal parameter
\(t=-x_2/y_2=12\cdot1681/62279\), with \(t/3\equiv2\bmod3\).
The parameter \(t_k\) of \([2k]P\) satisfies
\(v_3(t_k)=1+v_3(k)\) and \(t_k/(kt)\equiv1\bmod3\).
This follows by multiplication by a unit and then by three
in the odd formal group law. Translation by \(P\) gives
\(y_n=6+(3x_1^2-25)t_k+O(t_k^2)\) with integral local
coefficients, since the invariant differential \(dx/(2y)\)
has leading term \(dt\) at the identity. The linear
coefficient is \(23\), proving~\eqref{eq:localorbit70}.

Fix \(m\ge16\) and \(r\ge1\). We need primes \(\ell\)
satisfying
\begin{equation}\label{eq:pick70}
 \ell\equiv1\bmod 10,\quad
 (\ell-1)/2\equiv3^r\bmod 3^{r+1},\quad
 z_\ell\in8\Z_2,\quad z_\ell>0,\quad |1/z_\ell-m|<1/4 .
\end{equation}
The dyadic condition follows on requiring \(\ell\equiv1\)
modulo a sufficiently large power of two. Indeed \([2]P\)
has parameter of order two at two, and repeated doubling
tends to the identity in the formal group. Choose the
power large enough for the parameter to be divisible by eight
and translate back at the smooth integral point \(P\).
These congruences together give a reduced progression. On
the compact real oval the points \([\ell]P\) for primes
in this progression are equidistributed in the translated
circle coordinate. As in \cite[Lemma~6.1]{Poonen03}, apply
Vinogradov's theorem to the irrational angle of \([2]P\)
multiplied by \((\ell-1)/2\), expanding the progression
indicator by additive characters. Each nonzero frequency
remains irrational after a rational shift. The last two
conditions cut out a nonempty open arc together with its
reflection, since \(-1<z<4\) on the interior in the
abscissa coordinate. Thus a positive proportion of primes
satisfy~\eqref{eq:pick70}.

At stage \(s\ge1\) we can additionally require \(\ell>2^s\)
and
\[
       \sum_{p\mid d_\ell}p^{-2/3}<2^{-s}.
\]
Indeed for primes \(\ell>5\) the sets of prime factors of
\(d_\ell\) are disjoint, by the order test. For their union
\(B_H\) over \(5<\ell\le H\) the height bound in
Lemma~\ref{lem:orders70} gives
\(\sum_{p\in B_H}\log p\ll H^2\pi(H)\ll H^3/\log H\).
Set \(B=H^3/\log H\). By partial summation over primes up
to \(B\) and the last bound above \(B\),
\[
 \sum_{p\in B_H}p^{-2/3}
 \ll \frac{B^{1/3}}{\log B}
       +\frac{B^{-2/3}}{\log B}\frac{H^3}{\log H}
 \ll\frac H{(\log H)^{4/3}}=o(\pi(H)).
\]
This proves termination of a search by strict inequalities,
using rational arithmetic and real algebraic numbers.

\begin{proof}[Proof of Theorem~\ref{th:orbit70}]
\emph{Scheduling the two types of indices.}
Dovetail the following requests, serving at most one per
stage, and take \(\ell>13\) strictly increasing. To separate the two lists in the
real coordinate, choose their centres two units apart.
\begin{enumerate}
\item For each new distinct output of program \(i\) on \(e\),
request one prime with \(r=\nu+2,\ m=18+4\nu\).
\item For each pair with \(e\in W_i\), request infinitely
many primes with \(r=1,\ m=16+4\nu\).
\end{enumerate}
All searches use the additional denominator bound.
The set \(\mathcal L\) of selected primes is recursive by
the stage bound.

Put five and all prime factors of all selected \(d_\ell\)
in \(T^+\). Membership away from two and five is tested
by \(t_p\in\mathcal L\), and two is absent. The tail sum
bound proves convergence at \(2/3\), hence also
density zero. Put three and thirteen in \(T^-\). For every
odd prime \(q\notin\mathcal L\) include in \(T^-\) the
least good prime with order \(q\). For every pair
\(\ell,\ell'\in\mathcal L\), allowing equality, include
the least good prime with order \(\ell\ell'\).
These primes exist by Lemma~\ref{lem:orders70}. The two
sets are disjoint, and the second is recursive by checking
the order and minimality.
The prime-order choices have density zero by
Lemma~\ref{lem:cm70}, extending the choices to the missing
odd primes by the same least-prime rule. The product-order
choices up to \(H\) number \(O((\log H)^2)\), since their
orders are at most \(2H+1\) and \(\ell_s>2^s\).
To obtain any prescribed density, enumerate the primes
as \(p_j\) starting with \(j=1\) and take those for which
the fractional part of \(\sqrt2 p_j\) is less than a
rational approximation to \(\delta\) within \(1/j\).
Vinogradov's theorem in each progression gives the desired
density by comparison with fixed subintervals. Adding
\(T^+\) and removing \(T^-\) does not affect it.

\emph{Which points survive.}
If a point of \(E_5(L_\infty)\) has \(x=-4+39X\)
with \(X\in R\), then \(x,y\in\Q\) by
Lemma~\ref{lem:fivecurve70}. Thus \(X\in R_S\), and
\(y\in R_S\) by its monic equation. At thirteen the point
reduces to \(P\) or \(-P\), and at three to \(P=-P\)
in the reduced group. Lemma~\ref{lem:orders70}, applied
after a possible change of sign, gives \([n]P\) with
\(n\) odd. If \(|n|>1\), an unselected prime divisor
would force a denominator at its reserved prime. Two
selected prime divisors counted with multiplicity would
do the same. Hence \(|n|\in\mathcal L\). Conversely
both signs of every selected multiple have coordinates in
\(R_S\), and \(z_\ell/39\in R_S\) by the congruences at
three and thirteen.

\emph{Counting.}
For the cubic the reduction at thirteen is \(P\), which
rules out the negative sign since all selected primes are
one modulo five. The point \(P\) itself has \(y=6\), which
would require \(Y=-1/3\). Now
\eqref{eq:localorbit70} shows that the prescribed \(Y\)
belongs to \(R_S\) exactly for the primes bearing the
requested \(r=\nu+2\). Indeed \(13\equiv1\bmod3\) and
\(b=3^{r+1}\), and the factor thirteen in the denominator
is supplied by \(y_\ell-6\). The rational inverse affine
map fixes both coordinates uniquely, so these solutions
are distinct and exhaust the count. The projective cubic
is smooth since the affine change extends to an invertible
projective linear change of the nonsingular Weierstrass model.

\emph{Representing.}
For \(m\ge16\) the quadratic \(C_m\) is strictly positive
on the real line. Its leading coefficient is \(11m^2-13\)
and its discriminant is \(2973-1012m-1584m^2<0\).
Thus \(W\ne0\). Set
\[
    y=\frac{W^2+C_m(z)+U^2+V^2}{2W},\qquad w=W-y .
\]
Then
\[
 y^2=g(z),\qquad
 U^2+V^2+w^2=z^2(1+z)-11(mz-1)^2.
\]
Use the real embedding of the tower. The point just found
lies on the compact oval, so \(-1\le z\le4\).
The second identity excludes \(z=0\) and gives
\(|m-1/z|\le\sqrt{5/11}<1\).
The spacing between distinct centres of the two lists is
at least two. Thus the point must come from the second
list at exactly the requested pair.
Conversely each selected prime of that pair has
\(z=z_\ell>0\) and \(|m-1/z|<1/4\).
The right side of the sphere equation is positive and
is \(5\bmod8\) in \(\Z_2\), since \(z_\ell\in8\Z_2\).
Clear denominators by an odd square supported on \(T^+\).
The three-square theorem~\cite[Theorem~14.3.8]{Voight}
then gives \(U,V,w\in R_{T^+}\). Take \(W=y_\ell+w\).
This proves the required existence.

\emph{Geometry.}
Over the elliptic curve \(y^2=g(z)\) the sphere equation
is geometrically integral by rank three of the quadratic part
over the generic point and monicity in \(w\). The formulas
above are inverse on \(W=y+w\ne0\), and \(W\) does not
divide \(G\). The term \(-4W^2z^3\) gives degree five.
Rotation by \((3+4\mathrm i)/5\) in two coordinate planes
gives a dense orbit on each of the positive real spheres,
since this number is not a root of unity and \(5\in T^+\).
These orbits consist of \(R_{T^+}\)-points, and no real
point has \(y+w=0\) by positivity of \(C_m\).
They are Zariski dense in their fibres. Infinitely many
different primes of the second list provide distinct points
on the base curve. Their fibres together are Zariski dense,
as claimed.
\end{proof}

The file \path{checks/check_orbit70.py} tests the index
congruences, the Jacobi sum formula and the sphere identities.

\section[Four coordinates and degree four]{A smooth quartic with points everywhere locally}
\label{sec:quart70}

There is no need to take a difference of two squares
to introduce the elliptic ordinate in~\eqref{eq:oval70}.
The tangent at \(P\) permits a direct sum of three squares.
Keep the two sets of primes, the rings, the program indices
and the notation \(z=39X,\ g(z)=(z-4)^3-25(z-4)\) from
Theorem~\ref{th:orbit70}. Set
\begin{align}
 H(z)&=72+23z-26z^2,\qquad B_m(z)=H(z)+99(mz-1)^2,\notag\\
 Q_m(X,U,V,W)&=\big(U^2+V^2+W^2+B_m(z)\big)^2-144g(z).
 \label{eq:quart70}
\end{align}
The degree is measured in the four unknowns, with \(m\)
treated as a parameter.

\begin{theorem}\label{th:quart70}
For every integer \(m\ge16\) the affine hypersurface \(Q_m=0\)
is smooth and geometrically integral of degree four. It has
Zariski dense rational points and a point over every
\(\Z_p\), which at each \(p\) can be chosen independently
of \(m\). With \(m=16+4\langle i,e\rangle\), for every
ring \(R\) in Theorem~\ref{th:orbit70},
\[
             e\in W_i
      \quad\Longleftrightarrow\quad Q_m(R)\ne\varnothing .
\]
Here \(Q_m(R)\) denotes the zero set in \(R^4\).
In the affirmative case even \(Q_m(R_{T^+})\) is
Zariski dense.
\end{theorem}

\begin{proof}
The linear part of \(H\) is the tangent to \(12\sqrt{g(z)}\)
at zero. The coefficient of \(z^2\) is chosen to give
\begin{equation}\label{eq:tangent70}
 144g(z)-H(z)^2=z^2(1487+1340z-676z^2).
\end{equation}

\emph{The real interval.}
For real solutions \(g(z)\ge0\), leaving \([-1,4]\)
and \([9,\infty)\). In the first interval \(g\le125\)
and \(H\ge-252\). If \(|z|\ge1/4\), then
\(B_m\ge891-252>12\sqrt{125}\).
For \(z\ge9\) use \(g(z)<z^3\) and
\(B_m(z)\ge(99\cdot15^2-26)z^2>12z^{3/2}\).
In the remaining interval \(|z|<1/4\) we have \(H>64\).
Thus the only possible sign of the square root in
\eqref{eq:quart70} gives
\[
 0\le U^2+V^2+W^2
       =12\sqrt{g(z)}-H(z)-99(mz-1)^2 .
\]
At \(z=0\) the right side is \(-99\). For \(z\ne0\),
divide~\eqref{eq:tangent70} by
\(12\sqrt{g(z)}+H(z)>64\). We obtain
\[
   99(m-1/z)^2\le 1822/64,\qquad |m-1/z|<1.
\]
In particular \(Q_m(\Z)\) is empty for every \(m\ge16\).

Conversely if \(z>0\) and \(|m-1/z|<1/4\), then
\(z<7/100\) and \(12\sqrt{g(z)}+H(z)<160\).
The factor in parentheses in~\eqref{eq:tangent70} is
at least \(1487\) on this interval. Therefore
\begin{equation}\label{eq:margin70}
 12\sqrt{g(z)}-B_m(z)>
            \big(1487/160-99/16\big)z^2>0 .
\end{equation}

\emph{Arithmetic.}
An \(R\)-point determines a point \((z-4,y)\) of \(E_5\)
over the field by taking \(12y=U^2+V^2+W^2+B_m(z)\).
It is rational by Lemma~\ref{lem:fivecurve70}. Hence
\(X\in R_S\) and \(y\in R_S\) by the monic equation
\(y^2=g(z)\). We have used no division by twelve in \(R\).
The restriction on the index in the proof of
Theorem~\ref{th:orbit70} now applies. Since \(z\ne0\)
and \(|m-1/z|<1\), the point must belong to the second
list at the specified pair.

For a prime selected for that pair take \(z=z_\ell\) and
\(y=|y_\ell|\). Then \(12y-B_m(z)>0\) by~\eqref{eq:margin70}.
Since \(z\in8\Z_2\), \(y\) is even at two and
\(12y-B_m(z)\equiv-99\equiv5\bmod8\).
The same odd-square clearing and three-square theorem
as in Theorem~\ref{th:orbit70} give the required \(U,V,W\)
over \(R_{T^+}\). Rotations using the prime five again give
density on each of infinitely many fibres.

Without restrictions on denominators we can make the same
choices for any \(m\ge16\), independently of the program.
Use infinitely many primes satisfying~\eqref{eq:pick70}
with \(r=1\), which exist by the real equidistribution
argument there. This proves the rational density assertion.
At every finite prime put \(z=0\) and represent \(-99\)
by three squares in \(\Z_p\). For odd \(p\) first set one
square to one and use the fact that every residue is a sum
of two squares. The resulting solution lifts since the first
coordinate is a unit. At two take \(U=2,\ V=0\) and
\(W^2=-103\equiv1\bmod8\).

\emph{Geometry.}
The quartic \(B_m^2-144g\) has exactly two real roots,
both simple. Indeed its real roots can only occur for
\(|z|<1/4\), with \(B_m=12\sqrt g\). On that interval
\(g>0,\ g''<0\) and \(B_m''>0\). Thus \(12\sqrt g-B_m\)
is strictly concave, negative at both endpoints and
positive at \(1/m\). The two remaining roots form a
nonreal conjugate pair and must also be simple.
Writing \(A=U^2+V^2+W^2+B_m\), if \(A=0\) at a point
then \(g=0\) and \(g'\ne0\). If \(A\ne0\), vanishing
of the three square-coordinate derivatives would force
\(U=V=W=0\), where simplicity of the quartic just proved
excludes singularities.

Adjoining \(y=A/12\) identifies the variety with
\(U^2+V^2+W^2=12y-B_m(z)\) over \(y^2=g(z)\).
The rank-three quadratic part and monicity in \(W\)
give geometric integrality as in Theorem~\ref{th:orbit70}.
This also justifies the density argument by fibres.
The degree is four since \(W^4\) occurs.
\end{proof}

Smoothness refers only to the affine variety. The projective
closure is singular, for example at infinity along
\(z=0,\ U^2+V^2+W^2=0\) over the algebraic closure.

\begin{example}
For \(\ell=118411\) and \(m=60\) one has
\[
 (\ell-1)/2\equiv3\bmod9,\qquad
 59.785233<1/z_\ell<59.785234 .
\]
These strict bounds follow by binary doubling and addition,
rounding the lower and upper endpoints outwards to multiples
of \(2^{-256}\) after each operation. This checks the real
interval and the index residue. The stage schedule and the
prime support condition are separate requirements. In
particular the example makes no assertion about a program.
\end{example}
The script \path{checks/check_quart70.py} verifies the tangent
identity, the sign estimates and the finite local examples.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}